\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\title{Hodge and Tate classes and the recovery of coniveau on powers of rigid Calabi--Yau threefolds}
\author{Christopher D. Long}
\date{31 December 2026}
\hypersetup{pdftitle={Hodge and Tate classes and the recovery of coniveau on powers of rigid Calabi--Yau threefolds},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\kb}{\overline K}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\gln}{\texttt{constantterm/gln}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\maketitle
\begin{abstract}
Fix a good place where third cohomology has a unit root. For a rigid
Calabi--Yau threefold over a number field with large monodromy, we recover geometric coniveau
on its $n$th power by intersecting the filtrations from
$\lfloor n/2\rfloor+1$ prolongations of this one place. The bound is optimal.
Two suffice for algebraic classes on all powers at once. We compute the
intersection for every choice of prolongations. In the non-CM case,
we recover the known Hodge and generalized Hodge results and prove
the Tate and generalized Tate conjectures over every finite extension
at every prime. We use dyadic Mumford--Tate comparison for large monodromy
and the weight-one theorem of \gln\ for infinitely many unit roots.
For the Barth--Nieto quintic two published traces suffice to establish
the sharp recovery theorem independently of both inputs.
\end{abstract}

\section{One reduction, several comparisons}
Let $X$ be a smooth projective geometrically connected threefold over a
number field $K\subset\C$. Assume
\[
 h^{1,0}=h^{2,0}=h^{2,1}=0,\qquad h^{3,0}=1.
\]
These are the only Hodge number assumptions we use. In particular,
third cohomology has dimension two, of types $(3,0)$ and $(0,3)$.
Put $V=H^3(X(\C),\Q)$
and $V_\ell=H^3_{\et}(X_{\kb},\Q_\ell)$. Non-CM means
$\End_{\rm HS}(V)=\Q$. We use the following separate arithmetic condition.
\begin{equation}\tag{L}\label{eq:large}
 \text{At some rational prime $\lambda$, algebraic monodromy on $V_\lambda$
 contains $\SL(V_\lambda)$.}
\end{equation}
We prove below that one prime suffices for all. At a good place we fix a
smooth projective model. A good place $v$ of residue
characteristic $p$ and norm $q$ is called ordinary in this paper if the two
geometric Frobenius roots on third cohomology have slopes $0,3$, with
the valuation normalized to give $q$ value one.

Write $N^c H^i$ for the sum of kernels of restriction to complements of
closed subsets of codimension at least $c$, over the algebraic closure or
over $\C$. Here $i,c$ are nonnegative integers. We take rational Betti or $\Q_\ell$ coefficients. For $\ell\ne p$,
a prolongation $w$ of $v$ to $\kb$ identifies the cohomology of $X^n_{\kb}$
with that of the geometric special fibre by smooth proper base change.
Let $N^c_w$ denote the inverse image of the latter coniveau space.
The choice of identification of algebraic residue fields does not matter.

\begin{theorem}\label{th:recover}
Assume \eqref{eq:large} and fix an ordinary $v$. There is a sequence of
prolongations $w_1,w_2,\ldots$ of $v$, independent of $n,i,c$ and $\ell\ne p$,
such that for every $n\ge1$
\begin{equation}\label{eq:recover}
 N^c H^i_{\et}(X^n_{\kb},\Q_\ell)
  =\bigcap_{j=1}^{\lfloor n/2\rfloor+1}N^c_{w_j}
       H^i_{\et}(X^n_{\kb},\Q_\ell).
\end{equation}
No smaller positive number works in all degrees, even for one $\ell$.
For a fixed $1\le c\le3n$ the optimum across all degrees is
\[
  1+\left\lfloor\frac{n-\lceil c/3\rceil+1}{2}\right\rfloor .
\]
For the spaces spanned by geometric algebraic classes, two prolongations
suffice for all powers and codimensions simultaneously. One fails for
every $n\ge2$. The sequence may be obtained almost surely by independent
Haar translates of one prolongation.
\end{theorem}

The comparisons are made on full geometric cohomology. In particular,
the vectors being tested need have no Galois stability. The theorem
gives no lifting of a prescribed cycle modulo rational equivalence.

\subsection{The simultaneous conjectures}
For $L/K$ finite inside $\kb$ write $G_L=\operatorname{Gal}(\kb/L)$.
The rational Tate assertion means surjectivity of
\[
 \mathrm{CH}^c(X^n_L)\otimes_{\Z}\Q_\ell\longrightarrow
 H^{2c}_{\et}(X^n_{\kb},\Q_\ell(c))^{G_L}.
\]
For the generalized
Tate conjecture we test every $G_L$-stable subspace $U$ of $H^i_{\et}$
by requiring the Frobenius eigenvalues on $U(c)$ to be algebraic integers
at all but finitely many places of $L$. The assertion is that the largest
such $U$ is $N^c$. This agrees here with requiring
effectivity of weight $i-2c$ as in \cite[\S\S1.1--1.2]{ACV}. Indeed,
$q^{i-2c}/\gamma=\bar\gamma$ for each twisted eigenvalue $\gamma$
in a complex embedding, by purity, so the dual test is automatic.
We use geometric Frobenius unless specified and give $\Q_\ell(-1)$ Hodge--Tate weight one.

\begin{theorem}\label{th:main}
For every $n\ge1$ the following assertions hold.
\begin{enumerate}
\item If $V$ is non-CM, the rational Hodge and generalized Hodge
conjectures hold on $X^n_\C$.
\item Under \eqref{eq:large}, cohomology is semisimple and the rational
Tate cycle map is surjective over every finite $L/K$, at every $\ell$.
Geometric coniveau equals the largest subrepresentation with all
Hodge--Tate weights at least $c$ in filtration step $c$.
\item Under \eqref{eq:large}, the generalized Tate conjecture in the
Frobenius sense holds on all powers over all these fields and primes
if and only if there are infinitely many ordinary places of $K$.
\item At every ordinary reduction the Tate cycle map is surjective and
the Frobenius form of generalized Tate holds on every
power over every finite residue field extension for $\ell\ne p$, without
\eqref{eq:large}.
\end{enumerate}
\end{theorem}

We use two results for the general non-CM case.
\begin{description}
\item[(M)] The connected dyadic monodromy group on $H^3$ is the scalar
extension of its Mumford--Tate group. We use the number-field case of
Goel \cite[Theorem A and Corollary 3.5]{Goel}, based on the dyadic
comparison of OpenAI \cite[Theorem~15.3]{OAI}. We project the group
equality to the $H^3$ factor, forgetting the auxiliary Tate coordinate.
\item[(W)] A continuous semisimple $\overline{\Q}_\ell$-representation
over a number field with integral rational arithmetic Frobenius
polynomials of weight one outside a finite set, unramified there, is a
sum of constituents of covariant rational Tate modules of abelian
varieties after scalar extension. We use this implication from
\cite{gln}, detailed in Section~\ref{sec:ordinary}.
\end{description}

\begin{corollary}\label{cor:all}
Suppose $\End_{\rm HS}(V)=\Q$. On every power the rational Hodge
and generalized Hodge conjectures hold over $\C$. For every finite
$L/K$ and every $\ell$, the rational Tate and generalized Tate
conjectures hold over $L$. Theorem~\ref{th:recover} applies at
infinitely many places. The ordinary Tate assertion uses (M), and
the Frobenius coniveau assertion also uses (W).
\end{corollary}

\subsection{Relation to prior work}
The ordinary Hodge assertion is precisely a case of Arapura's
Theorem~3.15 \cite{Arapura}. Grothendieck's domination criterion, as
stated in \cite[Proposition~1]{Abdulali}, then gives the generalized
assertion since $\Sym^k V$ occurs on $X^k$ with a $(3k,0)$ part.
Pineda Montoya \cite[Theorems B, C and 5.1]{Pineda} gives the
generalized Hodge deduction and the ordinary Tate deduction at any
prime with full symplectic derived group. Take the auxiliary variety
to be a point. The only primitive column has length one and required
coniveau $(3-3)/2=0$. For the Tate test the auxiliary bound is zero,
so the sole partition of permitted weight is empty. The even factors
are algebraic after finite extension. The construction below supplies
the required middle projector and inverse pairing.
We give explicit supports to compare the filtrations. A related
calculation for a projected elliptic summand of level one appears in
\cite[Proposition~6.1]{PM}. Our middle cohomology has level three.
The finite-field calculation uses Frobenius graphs and divisibility,
as in work on cubic fourfolds and elliptic products
\cite{Zarhin,Kahn}. The question driving Theorem~\ref{th:recover} is
how many conjugates of the resulting larger support spaces are needed
to recover the characteristic-zero filtration.

\section{Supports and symmetric powers}\label{sec:decomp}
All even cohomology is algebraic. In degree two this follows from
Lefschetz $(1,1)$, in degree four by multiplying by a hyperplane section,
and in degrees zero and six from the fundamental and point classes.
The divisors may be chosen over $\kb$ by invariance of the
N\'eron--Severi group under extension of algebraically closed fields
in characteristic zero (equivalently, specialize divisors in connected
families on the Hilbert scheme). Degrees one and five vanish.
Choose dual even bases for the integration pairing, represented by
cycles over one finite extension. Subtract the corresponding even
K\"unneth components from the diagonal. The resulting codimension-three
cycle $D$ has class the middle component alone. It spans
$\bigwedge^2 V$ inside $V\otimes V$ by Poincar\'e duality, and likewise
in \'etale cohomology. We use no assertion of idempotence in a Chow ring.

Consider a K\"unneth summand with $m$ middle slots, with chosen even
basis elements of total codimension $e$ elsewhere. For
$0\le j\le\lfloor m/2\rfloor$ put
\begin{equation}\label{eq:block}
 k=m-2j,\qquad b=e+3j,\qquad i=2e+3m=2b+3k.
\end{equation}
Write $B_{k,b}$ for the sum of all copies at these indices in degree
$i$, over all such choices. Coefficient extensions are implicit.
The decomposition makes sense before imposing a monodromy hypothesis.

\begin{lemma}\label{lem:decomp}
Within the chosen summand the term of index $j$ consists of
$\binom mj-\binom m{j-1}$ copies of $\Sym^k V(-b)$, with
$\binom m{-1}=0$. It lies in $N^b$. The same holds in \'etale
cohomology, with the displayed Galois description after a single finite
extension independent of $n$ and $\ell$.
\end{lemma}
\begin{proof}
For any two-space $P$ the usual decomposition of $P\otimes\Sym^a P$
has terms $\Sym^{a+1}P$ and $(\det P)\otimes\Sym^{a-1}P$, omitting
the second if $a=0$. Multiplication splits by symmetrization. Inserting
an alternating pair and symmetrizing the last $a$ positions gives the
second summand, by evaluation on a highest vector and dimension.
Inductively each term in the tensor power is spanned by maps inserting
$j$ alternating pairs in disjoint positions and symmetrizing the $k$
free positions. The multiplicity follows by subtracting the adjacent
weight multiplicities. The splitting is functorial for $\GL(P)$.
Here $\det V=\Q(-3)$ and similarly for $V_\ell$.

Insert $D$ for each pair and the chosen cycles in the even positions.
The supports of these external products, leaving the remaining slots
free, have codimension at least $e+3j$. The ordinary permutations
on middle tensors are realized by factor permutations multiplied by
their signs, since degree three is odd. Finite sums use unions of
supports. The pair-insertion maps span the space of equivariant maps
from the indicated simple $\GL(P)$-module to the tensor power, since
their images span its isotypic part. Taking a basis of maps therefore
gives a direct sum of copies, each with this support bound.
Over the field of definition of the even bases all the even
slots are Tate and the same construction applies at every prime.
\end{proof}

\begin{proposition}\label{prop:geometric}
In the non-CM case the largest rational Hodge substructure with
both Hodge indices at least $c$ is
\begin{equation}\label{eq:global}
 N^c H^i(X^n(\C),\Q)=\bigoplus_{b\ge c} B_{k,b}.
\end{equation}
The same formula computes geometric \'etale coniveau over $\kb$.
\end{proposition}
\begin{proof}
The Hodge group on $V$ is connected reductive in $\SL_2$. Its
commutant consists of scalars even after extension of scalars.
It cannot be a torus, so it is $\SL_2$. Thus each $\Sym^k V(-b)$
is simple with extreme types $(3k+b,b)$ and $(b,3k+b)$.
In fixed degree, $k$ determines $b$. Even a diagonal copy across
multiplicities retains both endpoints. This computes the largest
substructure. Geometric coniveau lies in it by the Hodge theory of
supports \cite[\S1.2]{ACV}, and Lemma~\ref{lem:decomp} gives the
reverse inclusion. At $i=2c$ the surviving terms have $k=0$ and are
spanned by the indicated cycles. For \'etale cohomology comparison
for each open complement gives the upper bound, and all the supports
constructed above are defined over $\kb$.
\end{proof}

\section{Large monodromy and the Tate cycle map}
\begin{lemma}\label{lem:all}
Under \eqref{eq:large} the Zariski closure on $V_\ell$ is $\GL_2$
at every $\ell$, also after every finite extension of $K$.
\end{lemma}
\begin{proof}
The determinant is the inverse cube of the cyclotomic character, with
Zariski dense image in $\mathbf G_m$. Thus at $\lambda$ the group is
$\GL_2$, unchanged by finite restriction. If the identity component at
some $\ell$ fails to contain $\SL_2$, it is solvable. Indeed a nonzero
semisimple Lie subalgebra of $\mathfrak{sl}_2$ is the whole algebra.
Over a finite extension $F/K$ we may restrict to this component, so
over $\overline{\Q}_\ell$ the semisimplification is a sum of characters
by Lie--Kolchin. Each is unramified almost everywhere and de Rham above
$\ell$ by smooth proper comparison and stability under subquotients.

Such characters belong to abelian compatible systems over a common
number field of coefficients \cite[Remark~2.1 and \S2.4]{BH}. Choose a
place above $\lambda$ of this field. The sum of the transported
characters has the Frobenius polynomials of $V_\lambda|_{G_F}$ outside
a finite set, since full third cohomology has rational, prime-independent
polynomials there. Chebotarev and Brauer--Nesbitt contradict absolute
irreducibility at $\lambda$. This proves the lemma for the actual
representations, without assuming semisimplicity in advance.
\end{proof}

\begin{proposition}\label{prop:ar}
Under \eqref{eq:large} the \'etale version of \eqref{eq:global} holds,
and the right hand side is the largest $G_L$-subrepresentation with
all Hodge--Tate weights at least $c$ at every place over $\ell$.
The ordinary Tate assertion of Theorem~\ref{th:main} follows.
\end{proposition}
\begin{proof}
Enlarge $L$ by the field of definition of the cycles from
Lemma~\ref{lem:decomp}, taking a finite Galois extension. Over this field
the summands $\Sym^k V_\ell(-b)$ are absolutely irreducible by
Lemma~\ref{lem:all} (a Tate twist does not change invariant subspaces).
Their weights are $b,b+3,\ldots,b+3k$ at each embedding, by
Hodge--Tate comparison. As $i$ determines $b$ once $k$ is given, no
submodule of a sum of isomorphic copies can avoid the smallest weight.
The sums $B_{k,b}$ are stable over the initial field by functoriality.
Semisimplicity descends by averaging a splitting over the finite quotient.

For the geometric upper bound one can use comparison without any
Mumford--Tate assumption. The Betti coniveau space has both indices
at least $c$. Projection to $B_{k,b}$ is a Hodge map by the tensor
splitting. If geometric \'etale coniveau had nonzero projection for
$b<c$, the projected image would contain an entire simple Galois copy.
More explicitly, under Betti comparison the image is contained in the
scalar extension of the Betti projected space. Its span under
$\SL(V_\ell)$ remains in the image by Lemma~\ref{lem:all} and stability
of geometric coniveau. In a block the group acts on the symmetric
power alone. One can project to a single multiplicity coordinate
defined over $\Q$ using the chosen even bases and a rational tensor
splitting. A nonzero projection would fill that coordinate, whereas
the Betti projection misses the endpoint of index $b$. This is
impossible. Lemma~\ref{lem:decomp} proves the lower bound.

In degree $2c$ the Tate invariants after twisting by $c$ can occur
only in the $k=0$ terms. They are spanned over the enlarged field by
products of the given cycles. Averaging these classes, equivalently
using normalized proper pushforward of cycles along the finite base
change, gives surjectivity over $L$.
\end{proof}

In particular (M) implies \eqref{eq:large} for non-CM $V$, by the
Hodge group calculation. A CM middle space has an additional Hodge
endomorphism already on the square. The proof by the projected diagonal
alone would miss it.

\section{Unit roots and Frobenius coniveau}\label{sec:ordinary}
At a good place write the geometric polynomial as
\[
 P_v(T)=T^2-a_vT+q^3,\qquad a_v\in\Z,\qquad |a_v|\le2q^{3/2}.
\]
Here and below we use the Weil conjectures for smooth projective
varieties and the alternating middle pairing.
\begin{lemma}\label{lem:slope}
If $v$ is not ordinary, $q$ divides $a_v$.
\end{lemma}
\begin{proof}
Write $q=p^f$. By Katz--Messing \cite{KM}, $P_v$ is the polynomial
of $F^f$ on the two-dimensional rational crystalline space over
$W(\F_q)[1/p]$, with $F$ Frobenius-semilinear. Equal slopes are both
$3/2$. For distinct slopes the roots lie in $\Q_p$, since conjugates
over $\Q_p$ have the same valuation. Each eigenline is preserved by $F$, since $F$ commutes with its power and the eigenvalues are fixed by Witt Frobenius.
Writing $F=u\sigma$ on it, with $\sigma$ Witt Frobenius, gives
$v_p(F^f)=f v_p(u)$ with $v_p(p)=1$. Thus both normalized slopes are
integers. They are nonnegative and sum to three, leaving only $1,2$
in the nonordinary case. In both cases $v_p(a_v)\ge f$.
\end{proof}

\begin{proposition}\label{prop:ord}
Using (W), there are infinitely many ordinary places, including when $V$ is CM.
\end{proposition}
\begin{proof}
Otherwise consider $T_\ell=((V_\ell(1))^\vee)^{\rm ss}$ over
$\overline{\Q}_\ell$. At almost every place its \emph{arithmetic}
Frobenius polynomial is
\begin{equation}\label{eq:one}
 T^2-(a_v/q)T+q.
\end{equation}
Duality switches the Frobenius convention. Lemma~\ref{lem:slope} gives
integer coefficients and both roots have absolute value $\sqrt q$.
By (W) its Hodge--Tate weights belong to $\{0,-1\}$. Instead they are
$1,-2$ since $V_\ell$ has weights $0,3$ and semisimplification preserves
the multiset. This contradiction proves the assertion.
\end{proof}

\subsection{The precise external statement}
In \cite{gln} we take the first conjunct of
\texttt{Results.weights\_zero\_one\_iff\_abelian\_varieties}, then the
Galois clause and the forward implication of \texttt{GaloisForm.sum}.
The definition \texttt{WeilOfWeightOne} allows the coefficient field
$\Q$ and exactly the polynomials \eqref{eq:one}. The Frobenius condition
acts by the $q$th power on residues. In \texttt{Constituent} a positive
number of copies embeds in the representation denoted by \texttt{Tate}.
Its point map identifies $\Q_\ell^N/\Z_\ell^N$ equivariantly with
the $\ell$-primary torsion. Passing to inverse limits on the
$\ell^m$-torsion and inverting $\ell$ recovers the covariant Tate
module. The proper geometrically integral group scheme in that
definition is an abelian variety in characteristic zero. This explains
the weights and the direction of the weight-one theorem used here.

\begin{proposition}\label{prop:gt}
Under \eqref{eq:large}, infinitely many ordinary places are necessary
and sufficient for the simultaneous generalized Tate assertion in
Theorem~\ref{th:main}.
\end{proposition}
\begin{proof}
If only finitely many exist, $V_\ell(1)$ is effective by
Lemma~\ref{lem:slope} and \eqref{eq:one}, using geometric Frobenius
on $V_\ell(1)$. Yet $N^1 V_\ell=0$ by Proposition~\ref{prop:ar}.
Conversely, ordinary places remain ordinary after finite extension
since the roots are raised to the residue degree. We can therefore
split the even pieces as in Proposition~\ref{prop:ar}. Integrality
away from finitely many places persists under this restriction.

A simple constituent $\Sym^k V_\ell(-b)$ with $b<c$ has at each
ordinary place away from $\ell$ a twisted eigenvalue
$q^{b-c}\alpha^k$ with $\alpha$ a unit for a valuation above $p$.
This is nonintegral, also for $k=0$. Hence a subrepresentation passing
the test lies in the sum with $b\ge c$. Conversely all those terms
pass the test by integrality of both roots. This last implication
descends since an algebraic number with an integral positive power
is integral. Proposition~\ref{prop:ar} completes the proof.
\end{proof}

For rigid Calabi--Yau threefolds over $\Q$ in the scope of \cite[Theorem~3]{GY},
the infinitude premise also follows from their modularity and the positive
lower density theorem stated in \cite[Theorem~1.2]{WYZ}. The relevant
good traces are rational integers, so ordinarity at one coefficient
place suffices. This alternative uses the latter preprint only for
the classical modular case.

\subsection{A density refinement}
The following additional result (I) is used only for the refinement.
For a continuous $\ell$-adic representation over a number field,
unramified almost everywhere, suppose its arithmetic Frobenius
traces lie in $\Z$ and are bounded by $Cq^\theta$ on a set of
natural density one. Then its characteristic polynomials lie in
$\Z[T]$ outside a finite set. This is the integrality clause
of \texttt{IntegralRep.IsPure} under \texttt{IntegralRep.Main}
in the first conjunct of \texttt{Results.purity\_and\_riemann\_hypothesis}
in \cite{gln}. Density is taken among finite places ordered by norm.

\begin{corollary}\label{cor:density}
Using (W) and (I), ordinary places of residue degree one have positive
upper natural density over every finite extension of $K$. Under
\eqref{eq:large} as well, testing the generalized Tate condition on
a set of natural density one suffices.
\end{corollary}
\begin{proof}
Work over the extension in question. If this upper density were zero,
degree-one nonordinary places would have density one by the prime ideal
theorem. There $a_v/q$ is integral and bounded by $2\sqrt q$.
Apply (I) to $T_\ell$ of Proposition~\ref{prop:ord} to get integrality
of \eqref{eq:one} cofinitely. The same weight contradiction applies.
A zero-density exceptional set pulls back to one of density zero
under a finite extension, by bounding the number of places over each
place by the extension degree and using the prime ideal theorem.
Thus the ordinary-place test in Proposition~\ref{prop:gt} still works.
\end{proof}

\section{The extra supports at an ordinary fibre}\label{sec:finite}
Work at one ordinary place, with $\ell\ne p$. Use the same tensor
decomposition on the geometric special fibre $Y$. The chosen even
cycle classes and $D$ specialize to the classes used in that
decomposition by compatibility of specialization with cycle classes
and cup products. One can take closures over a finite extension of
the local trait and intersect with the fibre. Smooth proper base change
preserves the dual bases. After a finite residue extension the even
classes are fixed after twisting. Testing algebraic integrality of
a normalized eigenvalue is unchanged by a positive power, so we can
make this extension throughout.

Choose eigenvectors $x,y$ over $\overline{\Q}_\ell$ on the special
third cohomology, with roots $\alpha,\beta$. Their ratio is not torsion,
since it has nonzero valuation at a prime over $p$. These are nonreal
quadratic conjugates. Indeed real roots of absolute value $q^{3/2}$
and product $q^3$ would coincide, and the polynomial is rational.
Thus both orderings of the slopes occur among the embeddings at $p$.
This argument continues to apply over the enlarged residue field,
renaming its size $q$.

\begin{proposition}\label{prop:special}
In each summand $\Sym^k\langle x,y\rangle(-b)$ of the functorial
splitting of Lemma~\ref{lem:decomp}, geometric coniveau
$N^c$ is the subspace of forms divisible in the symmetric algebra by
\begin{equation}\label{eq:local}
 (xy)^t,\qquad t=\max\left(0,\left\lceil\frac{c-b}{3}\right\rceil\right).
\end{equation}
The full filtration is the direct sum of these spaces. The special fibre
satisfies the ordinary and generalized Tate assertions of
Theorem~\ref{th:main}.
\end{proposition}
\begin{proof}
For the monomial $x^a y^{k-a}$ the eigenvalue is $q^b\alpha^a\beta^{k-a}$.
Its largest integral power of $q$ dividing it in the algebraic integers is
$q^{b+3\min(a,k-a)}$. This uses both valuations above $p$ and integrality
away from $p$. On geometric coniveau $N^c$ every eigenvalue is divisible
by $q^c$ by purity and integrality for supports
\cite[Th\'eor\`eme~4.4]{Witt}. Supports defined over an extension give
the same bound by taking powers. Frobenius acts semisimply on these
tensor spaces since it does so on all factors. Consequently an upper
bound is the sum of the indicated monomial spaces. This reasoning uses
whole eigenspaces and permits coincidences across different summands.

For the converse, $D$ supplies a nonzero multiple of
$x\otimes y-y\otimes x$. Pull back on the first factor by the base
change of the $q$-power Frobenius endomorphism over $\F_q$. Its
pullback acts by geometric Frobenius, giving the same multiple of
$\alpha x\otimes y-\beta y\otimes x$ as a second algebraic class.
Since $\alpha\ne\beta$, both $x\otimes y$ and $y\otimes x$ are
algebraic with coefficients extended to $\overline{\Q}_\ell$. Pair $t$
letters of each kind. The external product of their $t$ pair classes
and the $j$ original determinant classes, together with the even
classes, is supported in codimension $b+3t$. The unpaired slots are
free. Symmetrizing those $k$ slots and taking linear combinations of
the pair-insertion maps as in Lemma~\ref{lem:decomp} gives the
monomial in each copy of the chosen splitting. Scalar extension is faithful
and commutes with sums of kernels. This proves the equation over
$\Q_\ell$ in its descended form.

The calculation gives exactly the effective Frobenius subspace, as in
\cite[Conjecture~1.3]{MR}. At $i=2c$ it leaves only balanced words
with $a=k/2$, all of whose slots are accounted for by cycles.
Invariants over any specified finite residue field extension descend
by normalized trace from a common larger field of definition.
\end{proof}

Propositions~\ref{prop:geometric}, \ref{prop:ar}, \ref{prop:gt} and
\ref{prop:special} prove Theorem~\ref{th:main}. Together with
Proposition~\ref{prop:ord} and the implication from (M), they prove
Corollary~\ref{cor:all}.

\section{Intersections and optimality}
Transport the unordered pair of Frobenius eigenlines back to
$V_\ell\otimes\overline{\Q}_\ell$ by a prolongation $w$ and denote it
by $P_\ell(w)$. For $g\in G_K$,
\[
 P_\ell(gw)=gP_\ell(w),\qquad N^c_{gw}=gN^c_w .
\]
Indeed specialization changes by precomposition with $g^{-1}$
and a residue field isomorphism. The decomposition group preserves
both lines by unramifiedness. The twist and even multiplicity spaces
do not affect the divisibility test. More explicitly, the blocks are
obtained by tensor operations on the middle space with a full
multiplicity space, and the local condition in each block is the same
on every multiplicity coordinate. It is therefore independent of the
choice of bases on those coordinates.

\begin{proposition}\label{prop:dim}
For any nonempty finite tuple of prolongations put
$R=\bigcup_j P_\ell(w_j)$ and $r=|R|$. In each summand of index $(k,b)$ from Lemma~\ref{lem:decomp}
the dimension of the intersection of the $N^c_{w_j}$ is
\begin{equation}\label{eq:dim}
 \max(0,k+1-rt),
\end{equation}
where $t$ is given by \eqref{eq:local}. Under \eqref{eq:large}, the
tuple recovers the entire filtration on $X^n$ exactly when $r>n$.
\end{proposition}
\begin{proof}
Choose a nonzero vector $z_A$ on each line $A\in R$. In the polynomial
ring on two generators, membership in all the spaces requires
divisibility by the least common multiple
$\prod_{A\in R} z_A^t$, up to scalars. Distinct lines give relatively
prime linear factors. The space of multiples in degree $k$ has
dimension \eqref{eq:dim}. If $r>n$, every term with $b<c$ vanishes
because $k\le n$, and the remaining terms are unrestricted.
Proposition~\ref{prop:ar} identifies this with global coniveau.
If $r\le n$, use the copy of $\Sym^n V_\ell$ with $i=3n$ and $c=1$.
Here $t=1$ and the intersection is nonzero although this copy
has global coniveau zero in step one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:recover}]
Fix a prolongation $w$. The stabilizer in $G_K$ of any geometric
line in $V_\ell$ is closed of infinite index. Otherwise an open
subgroup would stabilize the line, contradicting
Lemma~\ref{lem:all}. Its Haar measure is zero by disjoint translates.
For independent Haar elements $g_j$, any specified collision between
lines in $g_jP_\ell(w)$ and $g_hP_\ell(w)$ for $h\ne j$ has probability
zero by conditioning on $g_h$. The countable union over indices and
primes $\ell\ne p$ is still null. Thus a single sequence $w_j=g_jw$
attains $r=2s$ on every prefix of length $s$ at all these primes.
Since $r\le2s$ for any tuple, Proposition~\ref{prop:dim} proves the
uniform assertion and its sharpness.

For fixed $c$ put $d=\lceil c/3\rceil$. In a block with $b<c$,
$b\le3(n-k)$ by \eqref{eq:block}. Therefore $d\le n-k+t$ and
$k/t\le n-d+1$, using $t\ge1$ and $d\le n$. Equality occurs by
taking $d-1$ point slots and $k=n-d+1$ free middle slots with
$j=0$. The least $s$ with $2s>n-d+1$ gives the claimed optimum.

Finally, in degree $2c$ the coniveau space is the span of geometric
cycle classes on both sides, by Propositions~\ref{prop:ar} and
\ref{prop:special}. For $k>0$ one has $k$ even and $t=k/2$.
One pair of lines leaves a line in each such copy and two disjoint
pairs leave zero. The example $k=2,b=0,c=3$, padded by degree-zero
slots, proves necessity.
\end{proof}

For example, on $\Sym^4 V_\ell$ in degree twelve, each separate
ordinary comparison in step one leaves a three-space. Two disjoint
pairs still leave their product line. A third such comparison cuts the
intersection to zero. In step six the first space is already a line.

\section{A two-prime example}
Let $X$ be the smooth model $Y$ of the Barth--Nieto quintic in
\cite{Hulek}. It satisfies our Hodge assumptions, with $h^{1,1}=50$,
and has good reduction at every $p\ge5$
\cite[Theorem~2.1 and Lemma~2.3]{Hulek}. We give the arithmetic
test for large monodromy in enough detail to reproduce it from the
open torus.

Write $U$ for the locus in $\mathbf P^5$ with all coordinates nonzero
and $\sum x_i=\sum x_i^{-1}=0$. The computation of the boundary and
the even traces in \cite[proof of Theorem~3.2, p.~21]{Hulek} gives
\[
 a_p=p^3-19-\#U(\F_p).
\]
Scale to $x_0=1$. For $(s,t)\in\F_p^2$ let $C_p(s,t)$ count ordered
pairs of nonzero elements with sum $s$ and sum of inverses $t$.
Then the two equations give
\[
 \#U(\F_p)=
 \sum_{x,y,z\in\F_p^\times}
 C_p(-1-x-y-z,-1-x^{-1}-y^{-1}-z^{-1}).
\]
For the two primes needed here this reproduces the entries of
\cite[p.~21]{Hulek}. Write $\Delta_p=a_p^2-4p^3$.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$ & $\#U(\F_p)$ & $a_p$ & $\Delta_p$ & $v_3(\Delta_p)$ & unit part modulo $3$\\
\midrule
5 & 100 & 6 & $-464$ & 0 & 1\\
7 & 340 & $-16$ & $-1116$ & 2 & 2\\
\bottomrule
\end{tabular}
\end{center}
Both places are ordinary since $p\nmid a_p$. The discriminants factor as
\[
 6^2-4\cdot5^3=-16\cdot29,\qquad
 (-16)^2-4\cdot7^3=-36\cdot31.
\]
The first is a square in $\Q_3$ and the second is not, by reduction of
the unit parts modulo three. If the connected monodromy at three were
solvable, over $\overline{\Q}_3$ it would preserve a line.
Positive powers of both Frobenius elements belong to that component.
Neither power changes the eigenlines since neither eigenvalue ratio is
torsion. The first matrix has both lines rational over $\Q_3$, the
second has neither. This contradicts a common line. Hence
\eqref{eq:large} holds at three by the Lie algebra argument of
Lemma~\ref{lem:all}.

In particular Theorem~\ref{th:recover} applies at either place, and
the ordinary Tate cycle assertion holds over every number field, with
no use of (M), (W) or (I). These two traces alone do not prove
infinitude of ordinary places or determine the Betti endomorphism
algebra. They suffice for the sharp intersection calculation.

For example, in the middle tensor $V_\ell\otimes V_\ell$ of the square,
the determinant line is algebraic already in characteristic zero.
An ordinary comparison adds the line spanned by $xy$ inside
$\Sym^2 V_\ell$ after scalar extension. Two prolongations of the
place above $5$ with disjoint pairs of eigenlines remove this extra
line for every $\ell\ne5$ simultaneously. The place above $7$ is
used to certify monodromy and need not enter the intersection.

\paragraph{Preparation.}
OpenAI's ChatGPT assisted with the mathematical arguments, drafting,
literature searches, adversarial review and computational checks.
The author is \href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long (ORCID 0009-0002-7614-381X)}.

\end{document}